\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Finite Matroids, Cryptomorphic Axiom Equivalences, Matroid Duality, and the Rado--Edmonds Greedy Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{Matroids.lean}, namespace \texttt{MatroidTheory}) of finite matroid theory over ground sets $\mathrm{Fin}\,n$, built entirely from first principles without Mathlib or external packages. Representing finite subsets as Boolean indicator functions $\mathrm{Fin}\,n \to \mathsf{Bool}$ with cardinality defined via \texttt{List.countP} over \texttt{List.finRange}, we machine-check: (i) the finite subset cardinality algebra including insertion, erasure, modularity $|A \cup B| + |A \cap B| = |A| + |B|$, complementation, monotonicity, and finite extremality principles; (ii) finite matroids (\texttt{FinMatroid}) via the independent-set augmentation axiom, bases as maximal independent sets, equicardinality of bases, the basis exchange axiom, and the converse basis cryptomorphism reconstructing a matroid from any nonempty family satisfying basis exchange; (iii) the rank function, its characterization of independence ($r(S) = |S|$), and submodularity $r(A \cup B) + r(A \cap B) \le r(A) + r(B)$; (iv) circuits as minimal dependent sets, the circuit elimination axiom derived via rank submodularity, and existence and uniqueness of fundamental circuits $C(e, B)$; (v) matroid duality $M^*$, proving that complementary bases satisfy basis exchange via fundamental circuits, $(M^*)^* = M$, and the dual rank formula $r^*(S) + r(E) = |S| + r(E \setminus S)$; and (vi) the Rado--Edmonds greedy algorithm theorem establishing both forward optimality of the descending-weight greedy algorithm via prefix rank optimality and discrete Abel summation, and the constructive converse weight function certifying failure whenever augmentation fails. All 25 audited headline declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 05B35, 68W25.\\
\textbf{Keywords:} matroids, cryptomorphism, basis exchange, submodular rank, circuit elimination,\\
matroid duality, Rado--Edmonds theorem, greedy algorithm, Lean~4 formalization.

\section{Introduction}
Matroid theory, introduced by Whitney \cite{whitney1935} to unify linear independence in vector spaces and acyclicity in graphs, is renowned for its cryptomorphic axiom systems: the same combinatorial structure can be specified equivalently through independent sets, bases, rank functions, or circuits \cite{welsh1976,oxley2011}. Beyond structural combinatorics and duality, matroids provide the exact characterization of hereditary set systems on which the greedy algorithm finds a maximum-weight independent set for every nonnegative weight function, a landmark theorem established by Rado \cite{rado1957} and Edmonds \cite{edmonds1971}.

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{Matroids.lean}, namespace \texttt{MatroidTheory}) that develops this entire pipeline from scratch. Every definition and proof is checked directly against the Lean~4.37.1 kernel; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Subsets and Cardinality Algebra}

We represent finite subsets of the $n$-element ground set $E_n = \mathrm{Fin}\,n$ as Boolean characteristic functions $\mathrm{FinSet}\,n := \mathrm{Fin}\,n \to \mathsf{Bool}$, with standard pointwise operations \texttt{empty} ($\emptyset$), \texttt{univ} ($E_n$), \texttt{sub} ($\subseteq$), \texttt{union} ($\cup$), \texttt{inter} ($\cap$), \texttt{sdiff} ($\setminus$), \texttt{compl} ($A^c$), \texttt{insert}, \texttt{erase}, and \texttt{ofList}. Cardinality is defined computably by
\[
|S| := (\texttt{List.finRange}\;n).\texttt{countP}\;S \qquad (\texttt{FinSet.card}).
\]

\begin{lemma}[Cardinality Identities and Extremal Subsets]
For all $A, B, S \in \mathrm{FinSet}\,n$ and $a \in \mathrm{Fin}\,n$:
\begin{enumerate}
\item $|\emptyset| = 0$, $|E_n| = n$, $|S| \le n$, and $A \subseteq B \implies |A| \le |B|$ (\texttt{card\_mono}).
\item If $S(a) = \mathsf{false}$ then $|\mathrm{insert}(a, S)| = |S| + 1$ (\texttt{card\_insert}); if $S(a) = \mathsf{true}$ then $|\mathrm{erase}(a, S)| + 1 = |S|$ (\texttt{card\_erase}).
\item $|A \cup B| + |A \cap B| = |A| + |B|$ (\texttt{card\_union\_add\_inter}), $|A \setminus B| + |A \cap B| = |A|$\\ (\texttt{card\_sdiff\_add\_inter}), and $|A| + |A^c| = n$ (\texttt{card\_compl}).
\item If $|A| < |B|$, then there exists $x \in \mathrm{Fin}\,n$ with $B(x) = \mathsf{true}$ and $A(x) = \mathsf{false}$\\ (\texttt{exists\_mem\_sdiff\_of\_card\_lt}). Consequently, $A \subseteq B$ and $|B| \le |A|$ imply $A = B$\\ (\texttt{eq\_of\_sub\_of\_card\_le}).
\item Every nonempty predicate $P : \mathrm{FinSet}\,n \to \mathsf{Prop}$ attains both a maximum-cardinality witness (\texttt{exists\_max\_card}) and a minimum-cardinality witness (\texttt{exists\_min\_card}).
\end{enumerate}
\end{lemma}
\begin{proof}
Items (1)--(4) are proved by structural induction on lists \texttt{l : List (Fin n)} and specialized to \texttt{List.finRange n} using \texttt{List.nodup\_finRange} and \texttt{List.mem\_finRange}. Item (5) avoids enumerating the $2^n$ subsets by using classical induction on an upper bound $m \le n$: at step $m+1$, one tests whether a witness of exact cardinality $m+1$ exists (for \texttt{exists\_max\_card}) or whether a witness of cardinality at most $m$ exists (for \texttt{exists\_min\_card}).
\end{proof}

\section{Finite Matroids, Bases, and Basis Cryptomorphism}

\begin{definition}[Finite Matroid and Bases]
A \emph{finite matroid} $M$ on $\mathrm{Fin}\,n$ (\texttt{FinMatroid n}) consists of a predicate $\mathcal{I} : \mathrm{FinSet}\,n \to \mathsf{Prop}$ (\texttt{M.indep}) satisfying:
\begin{enumerate}
\item[(I1)] $\mathcal{I}(\emptyset)$ (\texttt{indep\_empty});
\item[(I2)] if $\mathcal{I}(J)$ and $I \subseteq J$, then $\mathcal{I}(I)$ (\texttt{indep\_hereditary});
\item[(I3)] if $\mathcal{I}(I)$, $\mathcal{I}(J)$, and $|I| < |J|$, then there exists $x \in J \setminus I$ such that $\mathcal{I}(\mathrm{insert}(x, I))$ (\texttt{indep\_aug}).
\end{enumerate}
A set $B$ is a \emph{basis} of $M$ (\texttt{IsBasis M B}) if $\mathcal{I}(B)$ and every independent $I$ with $B \subseteq I$ satisfies $I = B$.
\end{definition}

\begin{theorem}[Basis Structure and Exchange Axiom]
Let $M$ be a finite matroid on $\mathrm{Fin}\,n$.
\begin{enumerate}
\item Every independent set $I$ is contained in a basis $B$ of $M$ (\texttt{exists\_basis\_superset}).
\item Any two bases $B_1, B_2$ of $M$ satisfy $|B_1| = |B_2|$ (\texttt{basis\_card\_eq}).
\item \emph{(Basis Exchange)} If $B_1, B_2$ are bases and $x \in B_1 \setminus B_2$, then there exists $y \in B_2 \setminus B_1$ such that $\mathrm{insert}(y, \mathrm{erase}(x, B_1))$ is a basis of $M$ (\texttt{basis\_exchange}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), choose $B$ maximizing $|S|$ among independent supersets of $I$ via \texttt{exists\_max\_card}. For (2), if $|B_1| < |B_2|$, augmentation (I3) strictly enlarges $B_1$, contradicting maximality. For (3), $I := \mathrm{erase}(x, B_1)$ is independent with $|I| = |B_1| - 1 < |B_2|$; applying (I3) to $I$ and $B_2$ produces $y \in B_2 \setminus I$ with $\mathrm{insert}(y, I)$ independent. Since $x \notin B_2$, we have $y \ne x$ and hence $y \in B_2 \setminus B_1$, while $|\mathrm{insert}(y, I)| = |B_1|$ forces $\mathrm{insert}(y, I)$ to be a basis.
\end{proof}

\begin{theorem}[Basis Cryptomorphism]
Let $\mathcal{B} : \mathrm{FinSet}\,n \to \mathsf{Prop}$ be a nonempty family of subsets satisfying the basis exchange axiom: for all $B_1, B_2 \in \mathcal{B}$ and $x \in B_1 \setminus B_2$, there exists $y \in B_2 \setminus B_1$ such that $\mathrm{insert}(y, \mathrm{erase}(x, B_1)) \in \mathcal{B}$. Define $\mathcal{I}_{\mathcal{B}}(I) :\iff \exists B \in \mathcal{B},\; I \subseteq B$. Then $\mathcal{I}_{\mathcal{B}}$ defines a finite matroid $M_{\mathcal{B}}$ (\texttt{matroid\_of\_bases}) whose bases are precisely $\mathcal{B}$:
\[
\texttt{IsBasis}\;M_{\mathcal{B}}\;B \iff \mathcal{B}(B) \qquad (\texttt{matroid\_of\_bases\_basis\_iff}).
\]
\end{theorem}
\begin{proof}
First, induction on $|B_1 \setminus B_2|$ shows that all members of $\mathcal{B}$ have equal cardinality\\ (\texttt{basis\_system\_equicard}): if $|B_2| < |B_1|$, pick $x \in B_1 \setminus B_2$ and exchange it for $y \in B_2 \setminus B_1$, strictly decreasing $|B_1 \setminus B_2|$ while preserving $|B_1|$.

To verify (I3), let $I \subseteq B_{10} \in \mathcal{B}$, $J \subseteq B_2 \in \mathcal{B}$, and $|I| < |J|$. Among all $B \in \mathcal{B}$ with $I \subseteq B$, choose $B_1$ maximizing $|B_1 \cap B_2|$. If there existed $z \in B_1 \setminus (I \cup B_2)$, exchanging $z$ for some $y \in B_2 \setminus B_1$ would yield $B_1' \in \mathcal{B}$ with $I \subseteq B_1'$ and $|B_1' \cap B_2| = |B_1 \cap B_2| + 1$, contradicting maximality. Hence $B_1 \subseteq I \cup B_2$. If no $x \in J \setminus I$ belonged to $B_1$, then $B_1 \subseteq I \cup (B_2 \setminus J)$, yielding the contradiction
\[
|B_1| \le |I| + |B_2 \setminus J| < |J| + |B_2 \setminus J| = |B_2| = |B_1|.
\]
Thus some $x \in (J \setminus I) \cap B_1$ satisfies $\mathrm{insert}(x, I) \subseteq B_1$, proving (I3). Equality of bases follows directly from equicardinality of $\mathcal{B}$.
\end{proof}

\section{Rank Function, Submodularity, and Circuits}

For a finite matroid $M$ and subset $S \in \mathrm{FinSet}\,n$, let \texttt{IsMaxIndepSub M S I} assert that $I \subseteq S$ is independent and maximizes $|I|$ among independent subsets of $S$. Using \texttt{exists\_max\_card} and \texttt{Classical.choose}, we define the \emph{rank} $r_M(S) := |I|$ (\texttt{rank M S}). Every independent subset $I \subseteq S$ extends to a maximal independent subset $J \subseteq S$\\ (\texttt{exists\_maxIndepSub\_superset}).

\begin{theorem}[Rank Properties and Submodularity]
For every finite matroid $M$ on $\mathrm{Fin}\,n$ and all $A, B, S, T \in \mathrm{FinSet}\,n$:
\begin{enumerate}
\item $r_M(\emptyset) = 0$, $r_M(S) \le |S|$ (\texttt{rank\_le\_card}), and $S \subseteq T \implies r_M(S) \le r_M(T)$ (\texttt{rank\_mono}).
\item $M.\mathrm{indep}\;S \iff r_M(S) = |S|$ (\texttt{rank\_indep\_iff}), and every basis $B$ satisfies $|B| = r_M(E_n)$ (\texttt{rank\_basis\_eq}).
\item \emph{(Submodularity)} $r_M(A \cup B) + r_M(A \cap B) \le r_M(A) + r_M(B)$ (\texttt{rank\_submodular}).
\end{enumerate}
\end{theorem}
\begin{proof}
Properties (1) and (2) follow immediately from the extremal definition of $r_M$ and \texttt{eq\_of\_sub\_of\_card\_le}. For (3), pick a maximal independent subset $I \subseteq A \cap B$ ($|I| = r_M(A \cap B)$) and extend $I$ via \texttt{exists\_maxIndepSub\_superset} to a maximal independent subset $J \subseteq A \cup B$ ($|J| = r_M(A \cup B)$). Then $(J \cap A) \cup (J \cap B) = J$ and $I \subseteq J \cap A \cap B = (J \cap A) \cap (J \cap B)$. By modularity of cardinality and the bounds $|J \cap A| \le r_M(A)$ and $|J \cap B| \le r_M(B)$,
\[
r_M(A \cup B) + r_M(A \cap B) = |J| + |I| \le |J| + |J \cap A \cap B| = |J \cap A| + |J \cap B| \le r_M(A) + r_M(B). \qedhere
\]
\end{proof}

\begin{definition}[Circuits]
A subset $C \in \mathrm{FinSet}\,n$ is a \emph{circuit} of $M$ (\texttt{IsCircuit M C}) if $\neg M.\mathrm{indep}\;C$ and $M.\mathrm{indep}(\mathrm{erase}(x, C))$ for every $x \in C$.
\end{definition}

Every dependent set contains a circuit (\texttt{exists\_circuit\_sub\_dep}, by \texttt{exists\_min\_card}), and every circuit $C$ is nonempty with $r_M(C) + 1 = |C|$ (\texttt{rank\_circuit}).

\begin{theorem}[Circuit Elimination and Fundamental Circuits]
Let $M$ be a finite matroid on $\mathrm{Fin}\,n$.
\begin{enumerate}
\item \emph{(Circuit Elimination)} If $C_1, C_2$ are distinct circuits of $M$ with $e \in C_1 \cap C_2$, then there exists a circuit $C_3$ of $M$ with $C_3 \subseteq \mathrm{erase}(e, C_1 \cup C_2)$ (\texttt{circuit\_elimination}).
\item \emph{(Fundamental Circuit)} If $B$ is a basis of $M$ and $e \notin B$, then there exists a unique circuit $C$ of $M$ with $C \subseteq \mathrm{insert}(e, B)$; moreover, $e \in C$ (\texttt{circuit\_of\_insert\_basis}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), suppose toward a contradiction that $S := \mathrm{erase}(e, C_1 \cup C_2)$ were independent. Then $r_M(C_1 \cup C_2) \ge r_M(S) = |C_1 \cup C_2| - 1$. Since $C_1 \ne C_2$ are minimal dependent sets, $C_1 \cap C_2$ is independent, so $r_M(C_1 \cap C_2) = |C_1 \cap C_2|$. Applying \texttt{rank\_submodular} together with $r_M(C_i) = |C_i| - 1$ and $|C_1 \cup C_2| + |C_1 \cap C_2| = |C_1| + |C_2|$ gives the contradiction $|C_1| + |C_2| - 1 \le |C_1| + |C_2| - 2$. Hence $S$ is dependent and contains a circuit $C_3$.

For (2), $\mathrm{insert}(e, B)$ is dependent by maximality of $B$, so it contains a circuit $C$, which must contain $e$ since $B$ is independent. If two distinct circuits $C', C \subseteq \mathrm{insert}(e, B)$ existed, both would contain $e$, and (1) would produce a circuit $C_3 \subseteq \mathrm{erase}(e, C' \cup C) \subseteq B$, contradicting independence of $B$.
\end{proof}

\section{Matroid Duality and the Dual Rank Formula}

\begin{theorem}[Matroid Duality and Dual Rank Formula]
For any finite matroid $M$ on $\mathrm{Fin}\,n$, let $\mathcal{B}^*(B) :\iff \texttt{IsBasis}\;M\;B^c$ (\texttt{dualBases M}).
\begin{enumerate}
\item $\mathcal{B}^*$ is nonempty and satisfies the basis exchange axiom, inducing the dual matroid $M^* := \texttt{dual}\;M$ (\texttt{dual\_isMatroid}) with $\texttt{IsBasis}\;M^*\;B \iff \texttt{IsBasis}\;M\;B^c$ (\texttt{dual\_basis\_iff}).
\item Duality is an involution: $(M^*)^* = M$ (\texttt{dual\_dual}).
\item For every subset $S \in \mathrm{FinSet}\,n$,
\[
r_{M^*}(S) + r_M(E_n) = |S| + r_M(S^c) \qquad (\texttt{dual\_rank\_eq}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), given $B_1, B_2 \in \mathcal{B}^*$ and $x \in B_1 \setminus B_2$, let $A_i = B_i^c$. Then $A_1, A_2$ are bases of $M$ with $x \notin A_1$ and $x \in A_2$. Let $C \subseteq \mathrm{insert}(x, A_1)$ be the unique fundamental circuit (\texttt{circuit\_of\_insert\_basis}). Because $A_2$ is independent, $C \not\subseteq A_2$, so some $y \in C \setminus A_2$ exists; necessarily $y \ne x$, hence $y \in A_1 \setminus A_2 = B_2 \setminus B_1$. Then $A' := \mathrm{erase}(y, \mathrm{insert}(x, A_1)) = (\mathrm{insert}(y, \mathrm{erase}(x, B_1)))^c$ cannot contain any circuit $C'$ (otherwise $C' \subseteq \mathrm{insert}(x, A_1)$ forces $C' = C$ by uniqueness, contradicting $y \notin A'$). Thus $A'$ is independent of size $|A_1|$, hence a basis of $M$. Invoking \texttt{matroid\_of\_bases} yields $M^*$ and \texttt{dual\_basis\_iff}.

Part (2) follows by \texttt{FinMatroid.ext} since $(B^c)^c = B$. For (3), for any basis $B$ of $M$, the identities $|S \setminus B| + |S \cap B| = |S|$ and $|B \cap S^c| + |B \cap S| = |B| = r_M(E_n)$ yield $|S \setminus B| + r_M(E_n) = |S| + |B \cap S^c|$. Since $M^*.\mathrm{indep}\;I \iff \exists B\;(\texttt{IsBasis}\;M\;B \land I \cap B = \emptyset)$ (\texttt{dual\_indep\_iff}), every dual-independent $I \subseteq S$ satisfies $I \subseteq S \setminus B$ for some basis $B$, giving the upper bound $r_{M^*}(S) + r_M(E_n) \le |S| + r_M(S^c)$. Conversely, extending a maximal independent subset $J \subseteq S^c$ to a basis $B$ of $M$ yields the dual-independent set $I := S \setminus B \subseteq S$ with $|J| \le |B \cap S^c|$, establishing the reverse inequality.
\end{proof}

\section{The Rado--Edmonds Greedy Algorithm Theorem}

To state both directions of the Rado--Edmonds characterization cleanly, we define an \emph{independence system} $\mathcal{A}$ on $\mathrm{Fin}\,n$ (\texttt{IndepSystem n}) as a hereditary predicate containing $\emptyset$, together with the augmentation predicate \texttt{HasAug} $\mathcal{A}$. For a weight function $w : \mathrm{Fin}\,n \to \mathbb{N}$, define
\[
w(S) := \sum_{x \in \mathrm{List.finRange}\;n,\; S(x)=\mathsf{true}} w(x) \qquad (\texttt{weightSet}\;w\;S).
\]
Using verified insertion sort \texttt{sortDesc} producing a descending permutation $l = [e_0, \dots, e_{n-1}]$ of \texttt{List.finRange n} ($w(e_0) \ge \dots \ge w(e_{n-1})$), the greedy algorithm \texttt{greedySet} $\mathcal{A}\;w$ (specialized to \texttt{greedyBasis} $M\;w$ for matroids) scans $l$ from left to right starting from $\emptyset$, inserting $e_i$ whenever $\mathcal{A}.\mathrm{indep}(\mathrm{insert}(e_i, \mathrm{cur}))$.

\begin{theorem}[Rado--Edmonds Greedy Theorem \cite{rado1957,edmonds1971}]
\leavevmode
\begin{enumerate}
\item \emph{(Forward Optimality)} For every finite matroid $M$ on $\mathrm{Fin}\,n$ and weight function $w : \mathrm{Fin}\,n \to \mathbb{N}$, $G := \texttt{greedyBasis}\;M\;w$ is a basis of $M$ and satisfies
\[
\forall I,\quad M.\mathrm{indep}\;I \implies w(I) \le w(G) \qquad (\texttt{rado\_edmonds\_greedy\_optimal}).
\]
\item \emph{(Converse)} If an independence system $\mathcal{A}$ fails the augmentation axiom ($\neg \texttt{HasAug}\;\mathcal{A}$), then there exist a weight function $w : \mathrm{Fin}\,n \to \mathbb{N}$ and an independent set $J$ such that\\ $w(\texttt{greedySet}\;\mathcal{A}\;w) < w(J)$ (\texttt{rado\_edmonds\_converse}).
\item \emph{(Characterization)} An independence system $\mathcal{A}$ satisfies the matroid augmentation axiom if and only if the greedy algorithm produces a maximum-weight independent set for every weight function $w : \mathrm{Fin}\,n \to \mathbb{N}$ (\texttt{rado\_edmonds\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), maximality of $G$ holds because any rejected element $x$ failed independence against an earlier subset of $G$, hence fails against $G$ by heredity (\texttt{greedyBasis\_isBasis}). Let $l = \texttt{sortDesc}\;w\;(\texttt{List.finRange}\;n)$. By snoc-induction on duplicate-free lists\\ (\texttt{greedyOnList\_prefix\_isMaxIndepSub}), after scanning any prefix $P_k = l.\texttt{take}\;k$, the partial greedy set $G_k$ is a maximal independent subset of $P_k$. Because $l$ is duplicate-free, later iterations never modify membership in $P_k$, so every independent set $I$ satisfies
\[
|I \cap P_k| \le r_M(P_k) = |G_k| = |G \cap P_k| \quad \text{for all } k.
\]
We then apply a subtraction-free discrete Abel summation lemma (\texttt{sumList\_le\_of\_prefix\_countP\_le}): for any descending list $l$, if $(l.\texttt{take}\;k).\texttt{countP}\;I \le d + (l.\texttt{take}\;k).\texttt{countP}\;G$ for all $k$ (with $d = 0$ or $w \le b$ on $l$), then
\[
\sum_{x \in l} \mathbf{1}_I(x) w(x) \le d \cdot b + \sum_{x \in l} \mathbf{1}_G(x) w(x).
\]
Setting $d = 0$ and invoking permutation invariance of \texttt{sumList} yields $w(I) \le w(G)$.

For (2), failure of \texttt{HasAug} yields independent sets $I, J$ with $k := |I| < |J|$ such that $\neg \mathcal{A}.\mathrm{indep}(\mathrm{insert}(x, I))$ for all $x \in J \setminus I$. Define
\[
w(x) := \begin{cases}
k + 2 & \text{if } x \in I, \\
k + 1 & \text{if } x \in J \setminus I, \\
0 & \text{otherwise.}
\end{cases}
\]
Partitioning the descending list $l$ at thresholds $k+2$ and $k+1$ via \texttt{takeWhile}/\texttt{dropWhile} yields $l = l_1 \mathbin{++} l_2 \mathbin{++} l_3$: on $l_1$ (precisely $I$), heredity forces the greedy algorithm to accept all of $I$; on $l_2$ (precisely $J \setminus I$), the blocking condition forces every element to be rejected; on $l_3$, all elements have weight $0$. Hence $w(\texttt{greedySet}\;\mathcal{A}\;w) = w(I) = k(k+2) = k^2 + 2k$, whereas $w(J) \ge |J|(k+1) \ge (k+1)^2 = k^2 + 2k + 1 > w(I)$. Part (3) combines (1) and (2).
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and proofs in \texttt{Matroids.lean} (1{,}707 lines, 66{,}695 bytes, 105 theorems) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists the 25 headline declarations audited via \texttt{\#print axioms} and recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Insert cardinality & \texttt{FinSet.card\_insert} & \texttt{propext, Quot.sound} \\
Erase cardinality & \texttt{FinSet.card\_erase} & \texttt{propext, Quot.sound} \\
Modularity of cardinality & \texttt{FinSet.card\_union\_add\_inter} & \texttt{propext, Classical.choice, Quot.sound} \\
Complement cardinality & \texttt{FinSet.card\_compl} & \texttt{propext, Classical.choice, Quot.sound} \\
Cardinality monotonicity & \texttt{FinSet.card\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Difference witness & \texttt{FinSet.exists\_mem\_sdiff\_of\_card\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Basis extension & \texttt{exists\_basis\_superset} & \texttt{propext, Classical.choice, Quot.sound} \\
Basis equicardinality & \texttt{basis\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Basis exchange axiom & \texttt{basis\_exchange} & \texttt{propext, Classical.choice, Quot.sound} \\
Matroid from bases & \texttt{matroid\_of\_bases} & \texttt{propext, Classical.choice, Quot.sound} \\
Basis cryptomorphism & \texttt{matroid\_of\_bases\_basis\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Rank upper bound & \texttt{rank\_le\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Rank monotonicity & \texttt{rank\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Rank-independence iff & \texttt{rank\_indep\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Rank submodularity & \texttt{rank\_submodular} & \texttt{propext, Classical.choice, Quot.sound} \\
Circuit elimination & \texttt{circuit\_elimination} & \texttt{propext, Classical.choice, Quot.sound} \\
Fundamental circuit & \texttt{circuit\_of\_insert\_basis} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual is a matroid & \texttt{dual\_isMatroid} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual bases iff & \texttt{dual\_basis\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality involution & \texttt{dual\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual rank formula & \texttt{dual\_rank\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Greedy yields basis & \texttt{greedyBasis\_isBasis} & \texttt{propext, Classical.choice, Quot.sound} \\
Rado--Edmonds forward & \texttt{rado\_edmonds\_greedy\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Rado--Edmonds converse & \texttt{rado\_edmonds\_converse} & \texttt{propext, Classical.choice, Quot.sound} \\
Rado--Edmonds equivalence & \texttt{rado\_edmonds\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 25-declaration Lean~4.37.1 kernel axiom audit of \texttt{Matroids.lean} (namespace \texttt{MatroidTheory}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{Matroids.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}